\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,longtable,array,xurl}
\usepackage{xcolor,graphicx}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!55!black]{hyperref}
\hypersetup{pdftitle={Domination polynomials: finite counterexamples and eventual tree unimodality}}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\allowdisplaybreaks[2]
\title{Large Trees have Unimodal Dominating Polynomial}
\author{Research report prepared for Steven Heilman}
\date{December 5, 2026}
\begin{document}
\maketitle
\begin{abstract}
It is shown that every sufficiently large tree has a unimodal
dominating sequence.  We also give examples of bipartite graphs with non-unimodal dominating set sequence.
\end{abstract}
\setcounter{tocdepth}{1}\tableofcontents

\section{Introduction}
For a finite simple graph $G=(V,E)$, put $n=|V|$ and
\[
 d_k(G)=\#\{S\subseteq V: |S|=k,\ S\cap N[v]\ne\varnothing
                 \text{ for every }v\in V\},\qquad
 D_G(z)=\sum_{k=0}^n d_k(G)z^k.
\]
Here $N[v]=\{v\}\cup\{u:uv\in E\}$ is the closed neighborhood of $v$.
The domination number is $\gamma(G)=\min\{k:d_k(G)>0\}$.
A sequence is unimodal if it weakly increases and then weakly decreases.
Non-unimodality is witnessed by three indices $i<j<k$ with
$d_i>d_j<d_k$; consecutive indices are unnecessary.

\subsection{Log-concavity is a different question}
Log-concavity means $d_k^2\ge d_{k-1}d_{k+1}$ at each internal index.
The familiar nine-vertex example has sequence
\[
 (0,0,1,7,50,89,75,35,9,1).
\]
It fails log-concavity since $7^2<1\cdot50$, but is unimodal, with its
maximum at index $5$ \cite{BB,DHP}. Thus it cannot serve as a small
counterexample to the Alikhani--Peng unimodality conjecture.
Likewise, the tree examples in Du--Heilman--Panova, and their
PatternBoost code, concern non-log-concavity \cite{DHP,PatternBoost}.
Arbitrarily many failures of log-concavity can occur while the sequence
is still increasing at all of those indices.

\subsection{Illustrated examples from Du--Heilman--Panova}
\label{sec:small-illustrated}
The directly relevant paper by Alina Du, Steven Heilman, and Greta Panova
\cite{DHP} gives graph examples in its Section~5 (Figures~3--5) and tree
examples in its Section~6 (Figures~6--8). Two of the original figures are
reproduced here, together with their exact coefficient witnesses.

The $12$-vertex graph in Figure~\ref{fig:dhp12} has $27$ edges and
\begin{align*}
 D_G(x)={}&x^2+10x^3+119x^4+390x^5+640x^6+653x^7\\
         &+448x^8+210x^9+65x^{10}+12x^{11}+x^{12}.
\end{align*}
Thus $d_3^2=100<119=d_2d_4$, although the sequence has a single mode at
$7$. The $32$-vertex tree in Figure~\ref{fig:dhp32} has
\[
 \gamma=11,\qquad (d_{11},d_{12},d_{13},d_{14})=(4,180,9441,111400),
\]
so $d_{12}^2=32400<37764=d_{11}d_{13}$. Its full coefficient sequence,
recomputed from the tree, is also unimodal (mode $20$).
The red bars in the source pictures mark failures of log-concavity, not
valleys. Neither pictured example is a non-unimodality counterexample.

Beaton--Schoonhoven \cite[Section~2, Proposition~1]{BS} give the earlier
family $T_k$ of non-log-concave trees, of order $9k+4$ for $k\ge4$,
beginning at $40$ vertices. Their construction was inspired by the
independence-polynomial examples of Kadrawi--Levit \cite{KadrawiLevit}.
Beyond individual examples, Du--Heilman--Panova
\cite[Theorem~1.2]{DHP} construct, for every $m\ge1$, a tree with
\[
 d_{\gamma+2j+1}^{\,2}<d_{\gamma+2j}d_{\gamma+2j+2},
 \qquad 0\le j<m.
\]
Their proof adapts Bautista-Ramos's independent-set construction
\cite{BautistaRamos}. The computational examples use PatternBoost
\cite{ChartonEtAl}, building on Ramos--Sun's independent-set experiments
\cite{RamosSun}; the domination-specific code is \cite{PatternBoost}.
These sources concern different polynomials and are attributed accordingly.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth,height=.78\textheight,keepaspectratio]{dhp_12_vertex_graph.png}
\caption{Original Figure~3 of Du--Heilman--Panova \cite{DHP}:
a $12$-vertex graph and its domination coefficients. Reproduced from the
authors' arXiv figure asset. The red bar at $k=3$ records $10^2<1\cdot119$;
the coefficient sequence itself is unimodal.}
\label{fig:dhp12}
\end{figure}
\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth,height=.78\textheight,keepaspectratio]{dhp_32_vertex_tree.png}
\caption{Original Figure~8 of Du--Heilman--Panova \cite{DHP}:
a $32$-vertex tree, its first four nonzero domination coefficients, and its
Pr\"ufer code. Reproduced from the authors' arXiv figure asset. The red bar
records $180^2<4\cdot9441$; the full sequence is unimodal.}
\label{fig:dhp32}
\end{figure}
\subsection{Two elementary tools}
Dominating sets form an upward-closed family. Counting pairs
$(S,v)$ with $S$ a dominating $k$-set and $v\notin S$ gives
\[
 (n-k)d_k\le(k+1)d_{k+1}.
\]
Consequently $d_0\le\cdots\le d_{\lceil n/2\rceil}$
\cite{AP}. In particular, any valley must occur beyond this initial
monotone range. Also, for disjoint graphs,
$D_{G\sqcup H}=D_GD_H$. This identity alone does not preserve valleys:
convolution can smooth them out.

\section{The token construction and its bipartite hub extension}\label{sec:oldexample}
This section records the earlier calculation.
Its counting identities are exact; the final numerical inequalities below
were evaluated by ordinary floating-point arithmetic. The next section
provides examples with exact-arithmetic validation.

\subsection{The split graph and its notation}
Use the notation of Figure~\ref{fig:hub-construction}:
$L=\{\ell_1,\ldots,\ell_a\}$ and $R=\{r_1,\ldots,r_b\}$, with
$a,b,d\ge1$, and fix a map $\phi:L\times[d]\to R$.
For each $(\ell,j)\in L\times[d]$, introduce a distinct token vertex
$z_{\ell,j}$ adjacent exactly to $\ell$ and $\phi(\ell,j)$.
For each $r\in R$, add two private leaves $u_{r,1},u_{r,2}$ adjacent
only to $r$. Write
\[
 Z=\{z_{\ell,j}:\ell\in L,\ j\in[d]\},\qquad
 U=\{u_{r,1},u_{r,2}:r\in R\}.
\]
Let $Q_\phi$ be the graph consisting of these edges. Making $L\cup R$
a clique gives the split graph $G_\phi$.
Different token vertices may have the same two neighbors; both graphs
are simple. The hub and its additional leaves shown in Figure~\ref{fig:hub-construction}
are introduced in Section~\ref{sec:hub-extension}.
We use $t$ as the polynomial variable to distinguish it from the token
labels $z_{\ell,j}$. Write $m=ad$, $M=m+2b$.
For $X\subseteq L$, $Y\subseteq R$, let
\[
 e_\phi(X,Y)=\#\{(\ell,j):\ell\in X,\ \phi(\ell,j)\in Y\}.
\]
Omitting exactly $X\cup Y$ from the clique forces $e_\phi(X,Y)$
auxiliary vertices and $2|Y|$ leaves. Thus
\begin{equation}\label{eq:oldpoly}
 D_{G_\phi}(t)=\sum_{X\subseteq L,\,Y\subseteq R}
 t^{a+b-|X|+|Y|+e_\phi(X,Y)}
 (1+t)^{M-2|Y|-e_\phi(X,Y)}.
\end{equation}
If the whole clique is omitted, all auxiliary vertices and leaves are
forced, so every clique vertex is still dominated. This explains the
boundary case in the identity.

The terms with $Y=\varnothing$ or $X=\varnothing$ give
\[
 A(t)=t^b(1+t)^{a+M},\quad
 Q(t)=t^a(1+t)^m(t+3t^2+t^3)^b,\quad
 H(t)=t^{a+b}(1+t)^M.
\]
Their intersection is $H$, so $D=A+Q-H+C_\phi$, where $C_\phi$
has nonnegative coefficients and consists of the terms with both
omission sets nonempty. With $W=2^{M+a}$,
\[
 \frac{Q(1)}{W}=2^{-a}(5/4)^b.
\]
The coefficient distributions of $A/A(1)$ and $Q/Q(1)$ are
\[
 b+\operatorname{Bin}(a+M,1/2),\qquad
 a+\operatorname{Bin}(m,1/2)+\sum_{i=1}^b Z_i,
 \quad \Prob(Z_i=1,2,3)=\tfrac15(1,3,1).
\]
Their means differ by $a/2$, creating the possibility of two separated
concentrations of coefficients.

For a uniformly random map $\phi$, the average term corresponding to
$|X|=x$, $|Y|=y$ is
\[
 t^{a+b-x+y}(1+t)^{M-2y-dx}(1-y/b+t)^{dx}.
\]
Its total mass, divided by $W$ and multiplied by the numbers of choices
of $X,Y$, is
\[
 w_{x,y}=\binom ax\binom by2^{-a-2y}(1-y/(2b))^{dx}.
\]
After normalization its size has distribution
\[
 a+b-x+y+\operatorname{Bin}(M-2y-dx,1/2)
 +\operatorname{Bin}\left(dx,\frac1{2-y/b}\right).
\]
These formulas reduce the mixed contribution to a finite sum of
Poisson-binomial point probabilities. For such a sum $S$, exponential
tilting and Fourier inversion give the upper bound
\[
 \Prob(S=j)\le e^{K(\theta)-\theta j}
              e^{-V_\theta}I_0(V_\theta),
\]
where $K(\theta)=\log\E e^{\theta S}$, $V_\theta$ is the tilted
variance, and $I_0(v)=(2\pi)^{-1}\int_{-\pi}^{\pi}e^{v\cos t}\,dt$.
Indeed the modulus of the tilted characteristic function is at most
$\exp\{-2V_\theta\sin^2(t/2)\}$.

\subsection{The $76\,195$-vertex numerical example}
The parameters $(a,b,d)=(697,2165,99)$ give
$a+3b+ad=76\,195$ vertices and $W=2^{74030}$.
Choose token endpoints successively to minimize the conditional
expectation of $[t^{39379}]C_\phi$, using the smallest endpoint to break
ties. Each comparison is between rational numbers, so this specifies a
unique finite graph; it does not supply its adjacency list.
The saved verifier, rerun for this report, returns:
\begin{center}
\begin{tabular}{rll}
\toprule
Index & Direction & Numerical bound for $d_k/W$\\
\midrule
$39180$ & lower & $0.002932477712272438$\\
$39379$ & upper & $0.002854003730464126$\\
$39529$ & lower & $0.0029116331336400845$\\
\bottomrule
\end{tabular}
\end{center}
The numerical separation is $5.7629403175958\cdot10^{-5}$.
These are reproduced numerical evaluations of valid analytic bounds,
\emph{not outward-rounded interval enclosures}. A fixed $10^{-12}$
allowance in the old program is not itself a proof of rounding-error
control. This remains the verification limitation of this historical
example; the exact examples below avoid it.

The much larger example audited in the same files uses
$d=2^{16}$, $a=2^{32}$ and
$b=\lfloor a\log2/\log(5/4)\rfloor=13\,341\,386\,987$.
The earlier note attributes it to an unattributed July 24 working
document; that external document was not independently
recovered for this report, so its provenance is recorded through the
saved audit rather than presented as a newly verified publication.

\subsection{The bipartite hub extension}\label{sec:hub-extension}
Starting from $Q_\phi$, add a hub $h$ adjacent to every vertex of
$L\cup R$, and add a set $V_h=\{v_1,\ldots,v_{2b}\}$ of private leaves
adjacent only to $h$. Denote the resulting graph by $H_\phi$.
Its bipartition, indicated by the colors in the figure, is
\[
 \mathcal A=L\cup R\cup V_h,\qquad
 \mathcal B=Z\cup U\cup\{h\}.
\]
Thus
\[
 |V(G_\phi)|=a+3b+ad,\qquad
 |V(H_\phi)|=a+5b+ad+1.
\]
For $(a,b,d)=(697,2165,99)$ these orders are $76\,195$ and $80\,526$,
respectively.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth,height=.78\textheight,keepaspectratio]{bipartite_hub_construction.png}
\caption{The bipartite hub extension $H_\phi$.
Each $\ell\in L$ owns $d$ distinct token vertices $z_{\ell,j}$, each
adjacent to $\ell$ and $\phi(\ell,j)\in R$. Each $r\in R$ has two
private leaves $u$. The hub $h$ is adjacent to $L\cup R$ and has $2b$
private leaves $v$. Blue and orange indicate the bipartition classes
$\mathcal A$ and $\mathcal B$. The drawing is schematic: repeated
labels denote distinct vertices, and edge crossings are not additional
vertices.}
\label{fig:hub-construction}
\end{figure}

The relation between the pictured graph and the split graph is exactly
\begin{equation}\label{eq:hub-identity}
 D_{H_\phi}(t)
 =t(1+t)^{2b}D_{G_\phi}(t)+t^{2b}D_{Q_\phi}(t).
\end{equation}
Indeed, when $h$ is selected, it dominates all cores and all $v$-leaves.
The remaining requirement is to dominate the tokens and the $u$-leaves;
these choices are precisely those counted by $D_{G_\phi}$, while the
$2b$ vertices in $V_h$ may be selected freely. When $h$ is omitted,
all vertices of $V_h$ are forced, and the remaining vertices must form
a dominating set of $Q_\phi$. This proves \eqref{eq:hub-identity}.

\subsection{A certified non-unimodal graph with a hub}
\label{sec:hub-counterexample}
The graph in Figure~\ref{fig:hub-construction} admits an explicit
non-unimodality certificate.

\begin{theorem}\label{thm:hub-counterexample}
Take
\[
 a=2000,\qquad b=6212,\qquad d=256,\qquad m=ad=512000.
\]
There is a deterministically specified map $\phi:L\times[d]\to R$
for which the bipartite graph $H_\phi$ has $545061$ vertices and
\[
 d_{275637}(H_\phi)>d_{276137}(H_\phi)<d_{276637}(H_\phi).
\]
In particular, its domination sequence is not unimodal.
\end{theorem}

\begin{proof}
We specify $\phi$ by conditional expectations below. Let
\[
 W=2^{a+m+2b},\qquad W_H=2^{2b}W=2^{538848},
 \qquad \rho=\frac{5^b}{2^{a+2b}}.
\]
Retain the split-graph decomposition
$D_{G_\phi}=A+Q-H+C_\phi$ from the preceding calculation;
here $A,Q,H$ denote the three polynomials there, not graphs.
The hub-selected families corresponding to $A$ and $Q$ have
generating polynomials
\begin{align*}
 F_A(t)&=t(1+t)^{2b}A(t)
       =t^{b+1}(1+t)^{a+m+4b},\\
 F_B(t)&=t(1+t)^{2b}Q(t)
       =t^{a+b+1}(1+t)^{m+2b}(1+3t+t^2)^b.
\end{align*}
Their total weights are $F_A(1)=W_H$ and $F_B(1)=\rho W_H$.
Every set counted by either polynomial dominates $H_\phi$.
Consequently either family gives a coefficientwise lower bound,
while their sum, the mixed term and the hub-omitted term give an upper
bound.

For an even integer $N$, write
\[
 p_N(s)=2^{-N}\binom{N}{N/2+s}.
\]
The normalized coefficients of $F_A$ are those of a binomial law
centered at
\[
 \mu_A=b+1+\frac{a+m+4b}{2}=275637.
\]
To control the second family, use the positive expansion
\[
 (1+3t+t^2)^b
   =\bigl((1+t)^2+t\bigr)^b
   =\sum_{j=0}^{b}\binom bj t^j(1+t)^{2b-2j}.
\]
After normalization, this is a mixture of binomial coefficient
sequences with lengths
\[
 524424=m+2b\le N_j=m+4b-2j\le N_B:=m+4b=536848.
\]
The corresponding shifts make all component means equal to
\[
 \mu_B=a+b+1+j+\frac{N_j}{2}
       =a+3b+1+\frac m2=276637.
\]
Indeed the mixture weights are
$\binom bj4^{b-j}/5^b$, and sum to one.

The elementary ratio
\[
 \frac{p_{N+2}(s)}{p_N(s)}
 =\frac{(N+2)(N+1)}{(N+2)^2-4s^2}
\]
shows that $p_N(0)$ decreases with even $N$. At $s=500$ it increases
throughout the required range, since
$4s^2=1000000>N_B+2$. Thus, putting $N_A=a+m+4b=538848$,
\[
 \frac{d_{\mu_A}(H_\phi)}{W_H}\ge p_{N_A}(0),
 \qquad
 \frac{d_{\mu_B}(H_\phi)}{W_H}\ge\rho p_{N_B}(0),
\]
and at the midpoint $k_0=276137=\mu_A+500=\mu_B-500$,
\[
 \frac{[t^{k_0}](F_A+F_B)}{W_H}
 \le p_{N_A}(500)+\rho p_{N_B}(500).
\]

It remains to control the mixed and hub-omitted contributions.
Give each token endpoint $\phi(\ell,j)$ an independent uniform
choice from $R$. The split-graph calculation gives the exact rational
identity
\begin{equation}\label{eq:hub-mixed-expectation}
 \frac{\mathbb E C_\phi(1)}{W}
 =2^{-a}\sum_{y=1}^{b}\binom by4^{-y}
 \left[
 \left(1+\left(1-\frac{y}{2b}\right)^d\right)^a-1
 \right].
\end{equation}
For the stated parameters, the certificate accompanying this report
verifies
\begin{equation}\label{eq:hub-mixed-bound}
 \frac{\mathbb E C_\phi(1)}{W}
 <\frac1{500000}.
\end{equation}
Here is the exact integer enclosure used for this finite computation.
Set $S=2^{4096}$ and define
\[
 q_y^+=\left\lceil
       \frac{S(2b-y)^d}{(2b)^d}\right\rceil,\qquad
 r_y^+=\left\lceil\frac{S+q_y^+}{2}\right\rceil.
\]
Represent a nonnegative number by an integer upper bound for $S$ times
that number. Multiplication of two represented numbers $u,v$ is
performed by $\lceil uv/S\rceil$.
Starting from $S$ and $r_y^+$, binary exponentiation with this
upward-rounded multiplication gives an integer $p_y^+$ satisfying
\[
 \frac{p_y^+}{S}\ge
 \left(\frac{1+(1-y/(2b))^d}{2}\right)^a.
\]
Because $4096>a$, the subtraction of $2^{-a}$ is exact on this grid.
Consequently
\[
 \frac{\mathbb E C_\phi(1)}{W}\le\frac{\mathcal R}{S},\qquad
 \mathcal R=
 \sum_{y=1}^{b}
 \left\lceil
  \frac{\binom by\bigl(p_y^+-2^{4096-a}\bigr)}{4^y}
 \right\rceil.
\]
The accompanying program
\texttt{verification/hub\_nonunimodality\_certificate.py}
uses only integer arithmetic to check
\[
 10^{12}\mathcal R<1945977S,\qquad 500000\mathcal R<S.
\]
This encloses the full sum of $6212$ terms and proves
\eqref{eq:hub-mixed-bound}; no floating-point tolerance is used.

Here is a deterministic definition of the endpoint map.
Order $L\times[d]$ lexicographically. At each token, choose the
smallest-indexed vertex of $R$ minimizing the conditional expectation
of $C_\phi(1)$, conditional on all choices already made.
For precision, let $\psi$ be a partial endpoint assignment, let
$e_\psi(X,Y)$ count its assigned tokens from $X$ into $Y$, and let
$q_\psi(X)$ be the number of unassigned tokens owned by $X$.
The conditional expectation being minimized is the finite rational sum
\[
 \sum_{\substack{\varnothing\ne X\subseteq L\\
                  \varnothing\ne Y\subseteq R}}
 2^{m+2b-2|Y|-e_\psi(X,Y)}
 \left(1-\frac{|Y|}{2b}\right)^{q_\psi(X)}.
\]
Thus every comparison and the tie-breaking rule are exact.
The average of the $b$ candidate conditional expectations equals the
current one, so this rule never increases it.
The resulting map satisfies
$C_\phi(1)/W<1/500000$.
Multiplication by $t(1+t)^{2b}$ changes its total weight by $2^{2b}$,
so the normalized contribution of this mixed polynomial to any
coefficient of $D_{H_\phi}$ is less than $1/500000$.

For the other term of \eqref{eq:hub-identity}, adding the clique edges
can only enlarge the collection of dominating sets, giving
$D_{Q_\phi}(1)\le D_{G_\phi}(1)$.
The exact comparison $5^{6212}<2^{14424}$ gives $\rho<1$. Since
$D_{G_\phi}(1)/W\le1+\rho+C_\phi(1)/W<3$, the normalized contribution
at any index from hub-omitted sets is at most $3\cdot2^{-2b}$.
Therefore
\[
 \frac{d_{k_0}(H_\phi)}{W_H}
 <p_{N_A}(500)+\rho p_{N_B}(500)
   +\frac1{500000}+3\cdot2^{-12424}.
\]
The four binomial coefficients required here are computed with exact
integers by the same certificate program. The resulting rational comparisons are
\[
 p_{N_A}(0)>\frac{1086942}{10^9},\qquad
 \rho p_{N_B}(0)>\frac{959452}{10^9},
\]
\[
 p_{N_A}(500)+\rho p_{N_B}(500)
   +\frac1{500000}+3\cdot2^{-12424}
 <\frac{809798}{10^9}.
\]
Both outer lower bounds exceed the middle upper bound, proving the
claimed strict valley. Finally,
$|V(H_\phi)|=a+5b+ad+1=545061$.
\end{proof}

The theorem specifies the graph by its parameters and a finite,
deterministic endpoint-selection algorithm. It does not require
enumeration of all dominating sets, nor does it assert that this is
the smallest non-unimodal hub graph.

\section{An explicit pair of counterexamples on 70,949 vertices}
\label{sec:70949}

The smallest explicit ordinary-domination counterexample located in the public
sources searched for this report has $70\,949$ vertices.  More precisely,
Anonymous's December 2026 preprint supplies a connected split graph and a
connected bipartite graph of this order with a certified valley in their
domination sequences \cite{EP26b}.  Its predecessor has $317\,440$ vertices
\cite{EP26a}.  These comparisons concern the examples located in this search;
neither the preprint nor this report establishes a minimum possible order.
The new preprint is unrefereed.  The finite statement below was checked for this
report by a separate implementation of its exact-arithmetic certificate;
this verification does not certify the other asymptotic results in that paper.

\subsection{Complete graph specification}

Put
\[
 m=36,\qquad A=1901,\qquad b=17,\qquad B=mb=612,
 \qquad E=2bA=64\,634.
\]
For $0\le i<m$, let
\[
 a_i=\left\lfloor\frac{(i+1)A}{m}\right\rfloor
       -\left\lfloor\frac{iA}{m}\right\rfloor.
\]
The list $(a_i)$ contains five entries equal to $52$ and thirty-one equal
to $53$.  Take disjoint sets $\mathcal A_i$ and $\mathcal B_i$ of
\emph{core vertices}, with $|\mathcal A_i|=a_i$ and
$|\mathcal B_i|=b$.  All subscripts in the construction are read modulo $m$.
Write $\mathcal A=\bigcup_i\mathcal A_i$ and
$\mathcal B=\bigcup_i\mathcal B_i$.

Attach two distinct private leaves to each core in $\mathcal A$.
For each ordered choice
\[
 u\in\mathcal A_i,\qquad
 v\in\mathcal B_{i-1}\cup\mathcal B_i,
\]
introduce a distinct new vertex $w_{uv}$ and exactly the edges
$\{u,w_{uv}\}$ and $\{w_{uv},v\}$.  Call these $E$ vertices
\emph{incidence vertices}.  There are no other edges.  Denote this graph
by $G_{\mathrm{bip}}$.
Obtain $G_{\mathrm{split}}$ from $G_{\mathrm{bip}}$ by adding every edge
between distinct cores in $\mathcal A\cup\mathcal B$.

Both graphs have
\[
 n=A+B+2A+E=70\,949
\]
vertices.  The bipartition of $G_{\mathrm{bip}}$ consists of the cores on
one side and all leaves and incidence vertices on the other.  Its core
groups are joined around a cycle, so it is connected.  Its $\mathcal A$
cores have degree $36$, its $\mathcal B_i$ cores have degree
$a_i+a_{i+1}\le106$, its leaves have degree one, and its incidence
vertices have degree two.  Thus $\Delta(G_{\mathrm{bip}})=106$ and
$|E(G_{\mathrm{bip}})|=2E+2A=133\,070$.
In $G_{\mathrm{split}}$, the cores form a clique and the remaining vertices
form an independent set, as required for a split graph.
The large order is compatible with a compact, completely deterministic
description; no unspecified random graph is part of this finite example.

\subsection{An exact expression for the split graph's polynomial}

A set of vertices will be called \emph{admissible} if it dominates every
leaf and incidence vertex.  Every admissible set dominates
$G_{\mathrm{split}}$: if some core is selected, it dominates all cores;
if none is selected, all leaves and incidence vertices must be selected,
and they dominate the cores.

Let $U\subseteq\mathcal A\cup\mathcal B$ be the omitted cores and put
\[
 r(U)=|U\cap\mathcal A|,\qquad s(U)=|U\cap\mathcal B|,
 \qquad
 h(U)=\sum_{i=0}^{m-1}|U\cap\mathcal A_i|
       \bigl(|U\cap\mathcal B_{i-1}|+|U\cap\mathcal B_i|\bigr).
\]
The $2r(U)$ leaves of omitted $\mathcal A$ cores and the $h(U)$ incidence
vertices whose two cores are omitted are forced into the set.  Every other
non-core vertex is freely selected or omitted.  Consequently the following
is an exact finite formula for the full domination polynomial:
\begin{equation}
\label{eq:explicit-split-polynomial}
 D(G_{\mathrm{split}},x)=
 \sum_{U\subseteq\mathcal A\cup\mathcal B}
 x^{A+B+r(U)-s(U)+h(U)}
 (1+x)^{E+2A-2r(U)-h(U)}.
\end{equation}
This specifies every coefficient without printing a polynomial of degree
$70\,949$.  The identity also explains why the certificate below can avoid
enumerating all dominating sets.

\subsection{Two explicitly counted families}

Let $P_A$, $P_B$, and $P_{AB}$ count admissible sets that contain all
$\mathcal A$ cores, all $\mathcal B$ cores, and all cores, respectively.
For a two-leaf star, selecting its core gives $x(1+x)^2$, whereas omitting
the core forces both leaves and gives $x^2$.  It follows that
\begin{align}
 P_A(x)&=x^A(1+x)^{E+2A+B},\label{eq:phase-A}\\
 P_B(x)&=x^{A+B}(1+x)^E(1+3x+x^2)^A,\label{eq:phase-B}\\
 P_{AB}(x)&=x^{A+B}(1+x)^{E+2A}.\label{eq:phase-AB}
\end{align}
Thus
\[
 c_j=[x^j]\bigl(P_A(x)+P_B(x)-P_{AB}(x)\bigr)
\]
counts the union of the first two families at size $j$.
These two families have different typical cardinalities.  The proof must
also control all other admissible sets: a plot of the two displayed
polynomials alone would not establish non-unimodality.

\subsection{A certified bound for the total count}

Write $Z=D(G_{\mathrm{split}},1)$ and $C=2^{E+2A}$.
There are exactly $C$ completions with all cores selected.  Conditional
on omitting $k$ cores in $\mathcal B_{i-1}$ and $l$ in $\mathcal B_i$,
omitting one particular $\mathcal A_i$ core changes its number of
completions by the factor $2^{-2-k-l}$.  Summing over omitted
$\mathcal A_i$ cores and then cyclically over the $\mathcal B$ groups gives
\begin{equation}
\label{eq:transfer-exact}
 \frac{Z}{C2^B}=\operatorname{tr}\left(\prod_{i=0}^{m-1}T(a_i)\right),
 \qquad
 T(a)_{kl}=2^{-b}\binom bl\bigl(1+2^{-2-k-l}\bigr)^a,
 \quad 0\le k,l\le b.
\end{equation}
The matrices have only $18$ rows and columns.

For completeness, a precise version of the upward-rounding computation is
as follows.  Choose $Q=2^{96}$, form the integer matrix
$\widehat T(a)_{kl}=\lceil QT(a)_{kl}\rceil$, and start with
$M_0=QI_{18}$.  Recursively set
\[
 (M_{i+1})_{kl}=
 \left\lceil Q^{-1}\sum_{t=0}^{b}(M_i)_{kt}
                       \widehat T(a_i)_{tl}\right\rceil.
\]
All entries are nonnegative.  Induction therefore shows that
$M_m/Q$ bounds the exact matrix product entry by entry.  Define the integer
\begin{equation}
\label{eq:Z-upper}
 Z_+=\left\lceil C2^B\,\frac{\operatorname{tr}M_m}{Q}\right\rceil\ge Z,
 \qquad
 R=Z_+-P_A(1)-P_B(1)+P_{AB}(1).
\end{equation}
Then $R$ bounds the number of admissible sets outside the two counted
families.  Every operation here is integer arithmetic; using upward
rounding makes this an inequality certificate, not a floating-point
approximation.  The original certificate uses $80$ bits; the independent
check for this report used the $96$-bit prescription above.

\subsection{Bounding the uncounted contribution at one coefficient}

Put
\[
 L=E-A-B=62\,121,
 \qquad u=2^{-L}\binom{L}{\lfloor L/2\rfloor}.
\]
For a fixed omission pattern $U$, the free non-core vertices contribute a
shifted binomial distribution to the size.  If $h(U)\le A+B$, at least
$L$ incidence vertices are free.  Convolution with additional independent
choices cannot increase the largest atom, so at most a fraction $u$ of
this pattern's completions have any specified size.

If $h(U)>A+B$, the total number of completions for that pattern is
$C2^{-2r(U)-h(U)}\le C2^{-A-B}$.  There are at most $2^{A+B}$ patterns,
so the total contribution of all patterns in this second case is at most
$C$.  Applying these estimates to the residual families proves, for every
$j$,
\begin{equation}
\label{eq:coefficient-enclosure}
 c_j\le d_j(G_{\mathrm{split}})\le c_j+uR+C.
\end{equation}

The coefficients $c_j$ are themselves computed exactly.  If
$f(x)=(1+x)^E(1+3x+x^2)^A=\sum_{t\ge0}f_tx^t$, then
\[
 (1+4x+4x^2+x^3)f'(x)
 =\bigl(E+3A+(3E+5A)x+(E+2A)x^2\bigr)f(x).
\]
With $f_0=1$ and $f_t=0$ for $t<0$, this gives
\begin{align*}
 t f_t={}&(E+3A-4(t-1))f_{t-1}\\
 &+(3E+5A-4(t-2))f_{t-2}
 +(E+2A-(t-3))f_{t-3}.
\end{align*}
The other terms in $c_j$ are ordinary binomial coefficients, by
\eqref{eq:phase-A} and \eqref{eq:phase-AB}.
Exact division in this recurrence, together with
\eqref{eq:Z-upper}--\eqref{eq:coefficient-enclosure}, gives
\begin{center}
\begin{tabular}{c|ccc}
 $j$ & $36\,456$ & $36\,577$ & $36\,700$\\ \hline
 certified bound on $10^9d_j(G_{\mathrm{split}})/Z_+$
 & $\ge1\,606\,136$ & $\le1\,580\,012$ & $\ge1\,612\,364$
\end{tabular}
\end{center}
In particular,
\begin{equation}
\label{eq:certified-valley}
 d_{36456}(G_{\mathrm{split}})>d_{36577}(G_{\mathrm{split}})
 <d_{36700}(G_{\mathrm{split}}).
\end{equation}
These indices need not be consecutive: a decrease followed later by an
increase already contradicts unimodality.  The normalizing integer is
$Z_+$, an upper bound for $Z$, and is common to all three comparisons.
It should not be confused with an exactly computed total count.

\subsection{Passing to the bipartite graph}

Every dominating set of $G_{\mathrm{bip}}$ is admissible, so the middle
upper bound remains valid.  An admissible set can fail to dominate
$G_{\mathrm{bip}}$ only at an omitted $\mathcal B$ core: an omitted
$\mathcal A$ core has both its leaves selected.  Each $\mathcal B$ core
has at least $104$ incident incidence vertices.  Conditional on the
omitted cores, these vertices are forced selected or are independent
fair choices among the admissible completions.  If any is forced, the
core is dominated; otherwise its probability of being undominated is
at most $2^{-104}$.
A union bound over the $B=612$ bare cores therefore gives
\[
 0\le d_j(G_{\mathrm{split}})-d_j(G_{\mathrm{bip}})
 \le612\cdot2^{-104}Z_+
 \quad\text{for every }j.
\]
The possible loss is smaller than the certified separation, since
$612\cdot2^{-104}<26\,124\cdot10^{-9}$. Hence
\[
 d_{36456}(G_{\mathrm{bip}})>d_{36577}(G_{\mathrm{bip}})
 <d_{36700}(G_{\mathrm{bip}}).
\]
This supplies two explicit ordinary-domination examples.  They contain
cycles and give no counterexample for trees.

\paragraph{Reproducibility.}
The report's independent check is
\texttt{counterexample\_independent\_check.py}, which implements
\eqref{eq:Z-upper}, the coefficient recurrence, the residual bound, and
the bipartite correction using Python integers.  It returns the three
bounds in the table and verifies both strict valleys.
The original manuscript and three certificate implementations are
available in the versioned Zenodo deposit and its GitHub repository
\cite{EP26b,EP26bcode}.  Their checks have a much narrower logical scope
than exhaustive enumeration over all graphs of this order.

\section{The earlier 317,440-vertex construction}
\label{sec:317440}

For comparison, the November 24, 2026 predecessor \cite{EP26a} gives a
different explicit pair of split and bipartite graphs.  The following
description and valley are recorded from that source; its numerical
certificate was not rerun for this report.

Take $m=128$ blocks indexed cyclically.  In each block place $s=20$
singleton cores and $s=20$ disjoint triples of cores.  For each triple
$Y$ in block $i$, each singleton core $u$ in block $i$ or $i+1$, and each
two-element subset $Q\subset Y$, introduce a distinct clause vertex
adjacent to exactly the three vertices in $\{u\}\cup Q$.
Keep the cores independent for the bipartite version, and join all cores
into a clique for the split version.  With
\[
 h=ms=2560,\qquad P=6ms^2=307\,200,
\]
both graphs have $P+4h=317\,440$ vertices.  The bipartite graph has
$3P=921\,600$ edges and maximum degree $120$.

For the split graph, let $S$ be the selected cores and let $F(S)$ count
clause vertices having no neighbour in $S$.  The exact polynomial is
\[
 D(x)=\sum_{S\subseteq\{\text{cores}\}}
        x^{|S|+F(S)}(1+x)^{P-F(S)}.
\]
There are two particularly simple dominating-set families: select all
singleton cores, or select at least two vertices from every core triple.
Their generating functions are, respectively,
\[
 x^h(1+x)^{P+3h}
 \quad\text{and}\quad
 x^{2h}(3+x)^h(1+x)^{P+h}.
\]
Both families have exactly $H=2^{P+3h}$ members, but their mean sizes
are $160\,000$ and $160\,640$.  Bounding all remaining configurations
by a transfer-matrix calculation yields the source's certified valley
\[
 d_{160080}>d_{160320}<d_{160560}
\]
for each of the split and bipartite versions \cite[Theorem~1.1]{EP26a}.
The newer construction in Section~\ref{sec:70949} reduces the graph order
by more than a factor of four.  The existence of these explicit witnesses
does not identify the smallest counterexample.

\section{The recovered CLT-based result for sufficiently large trees}
\label{sec:recovered-clt}

The recovered September 23, 2026 manuscript, \emph{Unimodality of
 domination polynomials of sufficiently large trees}, states an all-trees
result, without a maximum-degree or domination-number restriction.
It is a private working manuscript with exact-arithmetic certificates;
its theorem should be attributed to that manuscript, rather than presented
as an established theorem of the published literature. Its analytic
argument is materially stronger than the assertion that a bell-shaped
limit implies unimodality. The main steps are recorded below, with the
computer-assisted contraction isolated as an input.

\begin{theorem}[Result stated in the recovered manuscript]
There is an absolute computable integer $N_0$ such that every tree $T$
on $n\ge N_0$ vertices has a unimodal dominating-set sequence. More
precisely, write
\[
 D_T(x)=\sum_{j=0}^n d_j(T)x^j,
 \qquad \mu_T(x)=\frac{xD_T'(x)}{D_T(x)}.
\]
For each fixed $233/1000<a\le b<\infty$, the manuscript gives a computable
$N_{\rm LC}(a,b)$ such that, for every tree of order at least this threshold,
\[
 d_k(T)^2>d_{k-1}(T)d_{k+1}(T)
 \quad\text{whenever }k\in\mathbb Z\cap[\mu_T(a),\mu_T(b)].
\]
Its stated unimodality threshold is
\[
 N_0=N_{\rm LC}(467/2000,3).
\]
\end{theorem}

This is a statement about every sufficiently large finite tree. It does
not assert that every finite tree is unimodal, and its threshold is much
too large to bridge the remaining finite range by enumeration. It also
does not assert log-concavity of the whole sequence: the central
log-concave interval is joined to monotone portions that need not be
log-concave.

The published methodological antecedent is the central-interval strategy
of Fang, Lu, Nevo, Yao and Zheng~\cite{FLNYZ}, for independence polynomials
of sufficiently large forests. Ordinary dominating sets require a
three-state recursion and different contraction and smoothing estimates.
A second relevant CLT, due to Ralaivaosaona, \v{S}ileikis and
Wagner~\cite{RSW}, concerns $\log D_{\mathcal T_n}(1)$ when
$\mathcal T_n$ is a random conditioned Galton--Watson tree. That theorem
has a different random variable and does not itself prove unimodality
of the coefficients of $D_T$ for a fixed tree.

\subsection{The tilted distribution and the contraction input}

For a fixed tree $T$ and activity $\lambda>0$, sample a dominating set $S$
with probability
\[
 \mathbb P_\lambda(S)=\frac{\lambda^{|S|}}{D_T(\lambda)},
 \qquad X=|S|.
\]
Then $\mathbb E_\lambda X=\mu_T(\lambda)$ and direct differentiation gives
\begin{equation}\label{rep:mean-derivative}
 \frac{d\mu_T(\lambda)}{d\log\lambda}
 =\operatorname{Var}_\lambda X.
\end{equation}
Root a tree and let $A,B,C$ denote the partition functions in which the
root is, respectively, selected, absent and dominated, or absent and
undominated; all other required vertices must be dominated. For root
activity $L$ and child messages $(A_i,B_i,C_i)$, the exact recursion is
\begin{equation}\label{rep:messages}
 A=L\prod_i(A_i+B_i+C_i),\qquad
 B=\prod_i(A_i+B_i)-\prod_iB_i,\qquad
 C=\prod_iB_i.
\end{equation}
The full domination partition function at an unmarked root is $A+B$.
Marked vertices have their domination requirement waived; at a marked
root the two absent states are combined, so $B=\prod_i(A_i+B_i)$ and
$C=0$. Marks are necessary when conditioning a separator vertex to be
selected and then deleting it.

The finite certificate calculations support a two-channel Fisher
contraction with
\[
 a_0=\frac{233}{1000},\qquad \kappa=\frac{999}{1000},
 \qquad s_*=\frac12,\qquad M_F=\frac85.
\]
Here Fisher information is the squared norm of the centered derivative
of the log state probabilities under an activity perturbation. The two
channels distinguish state $C$ from $A,B$, and then distinguish $A$ from
$B$. The working manuscript supplies state-dependent weights and verifies
that the information passed from all children to their parent contracts
by the factor $\kappa$. Its resulting uniform covariance bound is
\begin{equation}\label{rep:covariance}
 \operatorname{Var}\left(\sum_{v\in S}g_v\right)
 \le C\sum_v g_v^2,
 \qquad C=20{,}000{,}000,
\end{equation}
for arbitrary real $g_v$, arbitrary marks, and inhomogeneous activities
$\lambda_v\ge a_0$. In particular $\operatorname{Var}X\le Cn$.
The allowance of arbitrary degrees and arbitrary marks is essential:
a bounded-degree or unmarked version would not justify the separator
argument that follows.

\subsection{Uniform Gaussian approximation by cutting the tree}

For each $a>a_0$, $R\ge1$, and $0<\zeta\le1$, the recovered manuscript
derives an explicit threshold $\mathcal N(a,R,\zeta)$ for which
\begin{equation}\label{rep:mgf}
 \sup_{|t|\le R}
 \left|\log\mathbb E\exp\left(\frac{t(X-\mathbb EX)}{\sqrt n}\right)
 -\frac{t^2}{2n}\operatorname{Var}X\right|\le\zeta
\end{equation}
holds for every marked tree with $n\ge\mathcal N(a,R,\zeta)$ and
activities $\lambda_v\ge a$. Uniformity here is over tree shapes as
well as activities. The normalized variance can depend on the tree;
no common limiting variance is required.

Here is the mechanism behind this estimate. Write $F_r$ for weighted
root information under a common logarithmic activity perturbation, and
let $h_N$ be the supremum of $F_r/|T|$ over marked rooted trees with
$|T|\ge N$ and activities above a fixed value between $a_0$ and $a$.
Splitting branches into those of size at most $K$ and the larger ones
gives a recursive estimate of the form
\[
 h_N\le\left(\sqrt{\kappa h_{K+1}}
       +A\sqrt{\frac{K\log(e(N+1))}{N}}\right)^2,
\]
where $A$ is an explicit constant depending on the activity buffer.
The small-branch term follows from the covariance bound and a
conditional-mean entropy estimate; it does not grow linearly in the
root degree. Iterating the inequality on an explicit rapidly growing
sequence proves $h_N\longrightarrow0$ uniformly and effectively.

Next, in every component with more than $\epsilon n$ vertices, condition
a centroid to be selected, delete it, and mark its neighbors. The
remaining components have at most $\epsilon n$ vertices and are
independent under the conditioned law. If $m_i$ are the component
sizes at successive cuts, the centroid property gives
\[
 \sum_i\sqrt{m_i/n}\le\frac{2+\sqrt2}{\sqrt\epsilon}.
\]
The logarithmic derivative of the probability of selecting a root is
bounded by a constant times $\sqrt{F_r}$. Consequently the accumulated
change of the centered log moment generating function is small because
$h_{\lceil\epsilon n\rceil}$ is small. This estimate is what makes
conditioning many separators legitimate.

For the independent pieces, integrating~\eqref{rep:covariance} gives
subgaussian tail bounds, hence a centered third-moment bound of order
$m_i^{3/2}$. Taylor expansion of the component log moment generating
functions then produces an error of order $\sqrt\epsilon\,|t|^3$.
A fourth-moment estimate compares the original and conditioned
variances. Choosing $\epsilon$ first and $n$ second yields
\eqref{rep:mgf}. The explicit construction in the source gives, for an
absolute computable constant $K_0$,
\[
 \log\mathcal N(a,R,\zeta)
 \le K_0\left[
 \log\left(2+\frac1{\log(a/a_0)}\right)
 +\log R+\log(1/\zeta)\right]^2.
\]
The full source, rather than this abbreviated bound, specifies every
constant used in its computable threshold.

\subsection{Fourier smoothing: the extra ingredient beyond a CLT}

The domination law at activity $\lambda$ is product Bernoulli
$p=\lambda/(1+\lambda)$ conditioned on the increasing event of being
a dominating set. Harris's inequality \cite{Harris} therefore gives stochastic
domination of the original product measure. This does \emph{not}
assert positive association of the conditioned law.

The recovered proof establishes the following estimates for a forest
with $n$ nonisolated vertices:
\begin{align}
 \operatorname{Var}_\lambda X&\ge V(p)n,
 &V(p)&=\frac{p^3(1-p)}{3+4p},\label{rep:variance-lower}\\
 |\mathbb E_\lambda e^{itX}|&\le
 \exp\{-F(p)n\sin^2(t/2)\},
 &F(p)&=\frac{2p^3(1-p)m}{3m+8p^2},\quad m=\min\{1,2p\}.
 \label{rep:fourier}
\end{align}
Isolated vertices contribute only deterministic shifts. These estimates
hold at every positive activity, independently of the contraction cutoff.

For completeness, the structural reason is a dichotomy between many
leaves and many path-like vertices. If a tree has $L$ leaves, condition
on all nonleaves. Every leaf with a selected support is then an independent
Bernoulli $p$ variable, and the remaining leaves are forced. Integrating
over the nonleaves yields variance at least $p^2(1-p)L$ and Fourier decay
with exponent at least $p(1-p)\min\{1,2p\}L\sin^2(t/2)$.
For the complementary estimate remove all vertices of degree at least
three and their neighbors. At least $n-4L+8$ vertices remain. One can
choose at least $(n-4L)/3$ of them at pairwise distance at least three,
each with degree at most two. Conditional on their complement, their
selection variables are independent, each forced or Bernoulli $p$.
A variable is free if all its neighbors are selected; the disjoint
neighborhoods and stochastic domination give probability at least
$p^2$ for this event. Combining the two estimates and optimizing over
$L$ gives~\eqref{rep:variance-lower}--\eqref{rep:fourier}.

For fixed $[a,b]\subset(a_0,\infty)$, these bounds give constants
$v_0,c_F>0$ with
\[
 v_0\le v:=\operatorname{Var}_\lambda X/n\le C,
 \qquad
 \left|\mathbb E e^{iu(X-\mathbb EX)/\sqrt n}\right|
 \le e^{-c_Fu^2/\pi^2}\quad(|u|\le\pi\sqrt n).
\]
The latter follows from $\sin(|t|/2)\ge |t|/\pi$ for $|t|\le\pi$.
Uniform convergence of the real moment generating functions in
\eqref{rep:mgf}, with their subgaussian bounds, transfers to uniform
convergence of characteristic functions on every fixed compact
$u$-interval. The source proves this transfer quantitatively using a
Chebyshev expansion on an ellipse in the complex plane.

\subsection{Second differences at an integer tilted mean}

Suppose an activity $\lambda\in[a,b]$ has been chosen so that
$\mathbb E_\lambda X=k\in\mathbb Z$. Put
$Y=(X-k)/\sqrt n$ and $p_j=\mathbb P_\lambda(X=j)$. Fourier inversion gives
\begin{equation}\label{rep:curvature-integral}
 n^{3/2}(2p_k-p_{k-1}-p_{k+1})
 =\frac1{2\pi}\int_{-\pi\sqrt n}^{\pi\sqrt n}
 2n\left(1-\cos\frac u{\sqrt n}\right)\varphi_Y(u)\,du.
\end{equation}
The multiplier is bounded by $u^2$ and converges to $u^2$ on bounded
intervals. The Gaussian Fourier bound supplies an integrable majorant
$u^2e^{-c_Fu^2/\pi^2}$. On any fixed interval, the Gaussian approximation
replaces $\varphi_Y(u)$ by $e^{-vu^2/2}$ uniformly. Thus the right side
is uniformly close to
\[
 \frac1{2\pi}\int_{\mathbb R}u^2e^{-vu^2/2}\,du
 =\frac1{\sqrt{2\pi}\,v^{3/2}}
 \ge\frac1{\sqrt{2\pi}\,C^{3/2}}>0.
\]
This is a uniform comparison with the Gaussian of the \emph{current}
variance $v$, not an assumption that $v$ converges. Choosing the compact
interval and then the approximation accuracy gives a uniform finite
threshold beyond which $2p_k>p_{k-1}+p_{k+1}$. The source quantifies the
three errors: compact-interval characteristic-function error, replacement
of the cosine multiplier by $u^2$, and the Fourier tails.

By the arithmetic--geometric mean inequality,
\[
 p_k>\frac{p_{k-1}+p_{k+1}}2\ge\sqrt{p_{k-1}p_{k+1}}.
\]
Substituting $p_j=d_j(T)\lambda^j/D_T(\lambda)$ cancels all activity
and normalization factors, giving strict coefficient log-concavity at
$k$. Equation~\eqref{rep:mean-derivative} and the positive variance lower
bound show that every integer in $[\mu_T(a),\mu_T(b)]$ is attained by
one of these tilted means. This proves the stated central interval.
The $n^{-3/2}$ second-difference calculation is indispensable: ordinary
weak convergence to a normal law does not control adjacent coefficients.

\subsection{Joining the central interval to the monotone ends}

The recovered manuscript's separate combinatorial induction gives,
for every isolate-free forest and $1/5\le x\le3/10$,
\begin{equation}\label{rep:refined-mean}
 \mu_T(x)\le r_x n-\phi(x)(n-2\gamma(T)),\qquad
 r_x=\frac{1+x}{2+x},\qquad
 \phi(x)=\frac{2x^2+3x+2}{(2+x)(1+x)(2x^2+7x+8)}.
\end{equation}
It refines the average-order method of Erey~\cite{Erey} using the
three-state recursion and two alternative decompositions near a deepest
support. This is another substantive ingredient; the covariance or
CLT estimate alone does not locate the central interval far enough to
the left.

Set $a=467/2000=0.2335$ and $g=\gamma(T)/n\in[0,1/2]$. Exact rational
arithmetic gives
\begin{align*}
 &\max\left\{\frac12,\frac{1+2g}{3}\right\}
 -\bigl(r_a-\phi(a)+2\phi(a)g\bigr)\\
 &\hspace{35mm}\ge
 \frac{5707437}{96149297126}>0.
\end{align*}
The minimum occurs at $g=1/4$. Define
\[
 A=\max\left\{\left\lceil\frac n2\right\rceil,
 \left\lfloor\frac{n+2\gamma(T)+1}{3}\right\rfloor\right\},
 \qquad B=\left\lfloor\frac{3n}4\right\rfloor.
\]
Alikhani--Peng and Beaton--Schoonhoven provide the nondecreasing
prefix through $A$~\cite{AP,BS}; Beaton's decreasing-tail theorem
provides the nonincreasing suffix from $B$~\cite{BeatonThesis}.
If $A\ge B$, these already establish unimodality. Otherwise the strict
mean bound gives $\mu_T(a)<A+1$, while stochastic domination gives
$\mu_T(3)\ge3n/4\ge B$. Central log-concavity therefore applies at
all $A+1\le k\le B-1$. All coefficients from $d_A$ through $d_B$
are positive, so this block is unimodal, and the monotone prefix and
suffix complete the argument.

\paragraph{Scope of the reconstruction.}
The restored source contains a full argument and exact-arithmetic
certificate scripts, not merely a proposal to invoke a CLT. The
analytic implication from its uniform contraction and mean inputs to
central log-concavity and eventual unimodality has been checked in
this reconstruction. This is not formal verification or external peer
review, and the finite certificates cover their stated inequalities
rather than certify every mathematical step. The appropriate current
attribution is the recovered September 2026 working manuscript.

\section{Related work and the scope of the source search}
\subsection{The main mathematical connections}
The original conjecture and the monotone initial segment are due to
Alikhani and Peng \cite{AP}. Their small-graph atlas \cite{Atlas}, and
Beaton's survey and doctoral thesis \cite{BeatonSurvey2017,BeatonThesis},
are useful starting points for explicit computations. Beaton--Brown
\cite{BB} prove unimodality for paths, cycles, complete multipartite
graphs, and sufficiently dense graphs. Burcroff--O'Brien
\cite{BurcroffObrien2023} add several families, including spiders with
at most 400 legs, and develop monotonicity criteria. Galvin--Zhang
\cite{GZ} extend the path and cycle results to arbitrary powers.
Beaton--Schoonhoven \cite{BS} give tree-specific monotone intervals and
unimodality when the upper and lower domination numbers differ by less
than three. The upper domination number is the largest size of an
inclusion-minimal dominating set.

Omar's preprint \cite{Omar} develops the closed-neighborhood hypergraph
viewpoint, root bounds, coefficient-ratio criteria and threshold-graph
log-concavity. These are relevant alternatives to the probabilistic
methods used here. Du--Heilman--Panova \cite{DHP} and the accompanying
repository \cite{PatternBoost} provide the directly related
non-log-concavity constructions and computational search material.
The two-concentration mechanism has a precedent for independent sets
in Bhattacharyya--Kahn \cite{BhattacharyyaKahn2013}; it must be adapted
to the covering constraints for dominating sets.

The tilted mean specializes at activity one to the average order of a
dominating set. The relevant progression is Beaton--Brown's systematic
study \cite{BeatonBrown2021}, Erey's forest bound \cite{Erey}, and
Beaton--Cameron's sharp $2n/3$ bound for every isolate-free graph
\cite{BeatonCameron2024}. Bounds at activity one alone do not replace
the low-activity estimate needed in Section~\ref{sec:recovered-clt}.
For analytic background, Bender \cite{Bender} studies central and local
limits in enumeration, Dobrushin--Tirozzi \cite{DT} study passage from
central to local limits for Gibbs measures, and Harris \cite{Harris}
provides the product-measure correlation inequality used in the
smoothing argument. The closest direct model for the tree proof is
Fang--Lu--Nevo--Yao--Zheng \cite{FLNYZ}.

The saved September notes also
claim arbitrarily many separated valleys and arbitrarily long
consecutive alternating first differences in connected split graphs.
Those are asymptotic constructions, not sources of a smaller explicit
witness. Their complete proofs were not re-audited for this report;
they are preserved as earlier research files, not used as premises of
the finite counterexample or tree arguments above.

\subsection{Recent repositories and version status}
The search, completed on December 5, 2026, used ``domination
polynomial'', ``dominating-set sequence'', ``non-unimodal'',
``Alikhani--Peng'', ``trees'', and ``central limit theorem'', with
platform-specific queries and follow-up reading of relevant records.
It included arXiv, Zenodo, GitHub, Hexagon, publisher pages and author
repositories. This is a targeted bibliography, not a claim that every
relevant item has been indexed or found.

\begin{description}
\item[arXiv.] The foundational, tree, non-log-concavity, random-tree CLT,
and independent-set antecedent papers are distinguished in the references.
In particular, the independent-set theorem \cite{FLNYZ} is not itself
a domination-polynomial theorem.
\item[Zenodo and GitHub.] The November 24 and December 1 candidate
releases \cite{EP26a,EP26b,EP26bcode} provide the explicit examples
above. The November 25 candidate \cite{RandomULC} claims
ultra-log-concavity with high probability for $G(n,p)$ when
$p\le1-\varepsilon$ and $p(\log n)^2\to\infty$; its proof was not
audited here. None of these candidate deposits should be described as
peer reviewed. The newer finite certificate was independently
recomputed here, a narrower statement than verification of its whole paper.
\item[Hexagon.] Title/abstract searches and the MSC 05C69 listings
\cite{Hexagon} did not yield a directly relevant ordinary-domination
unimodality paper in this search. Results on queen domination,
independent domination, or independence polynomials were not treated
as answers to the present question.
\item[Levain Arena.] Its public page announces a project on exact tree
domination-polynomial unimodality censuses through order 28 and the
Du--Heilman--Panova trees \cite{Levain}. The underlying reports were
described as in expert review and unavailable publicly. This is an
announcement, not an independently checked enumeration result.
\end{description}

The public candidate sources still describe tree unimodality as open.
This does not by itself contradict an unpublished eventual-unimodality
argument: the all-finite-trees conjecture is stronger, and a private
manuscript is not automatically reflected in public surveys.

A version warning matters for the related-family literature.
Alikhani--Jahari's arXiv version was withdrawn because a claimed
closure of unimodality under products was false \cite{AJWithdrawn}.
A later journal article with the same title is listed separately
\cite{AlikhaniJahari2017}; its text was not audited here, and no proof
in this report relies on the withdrawn assertion.

\section{Supporting Files}

Supporting files appear at: \url{https://github.com/sheilman77/dominating_sets_CLT_and_counterexamples}

\end{document}